\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{hyperref}
\hypersetup{hypertexnames=false}
\usepackage{microtype}
\usepackage{booktabs}

\newcommand{\R}{\mathbb{R}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\bis}{\operatorname{bis}}
\newcommand{\arm}{\operatorname{arm}}
\newcommand{\ch}{c}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\title{Distinct distances in general position:\\
       an explicit improvement of the bound $n/3$}
\author{Adam McKenna\thanks{\href{mailto:adam@flounder.net}{adam@flounder.net}}}
\date{Version 2.0.2, December 2026\\[4pt]
      \small DOI: \href{https://doi.org/10.5281/zenodo.23680960}{10.5281/zenodo.23680960}}

\begin{document}
\maketitle

\begin{abstract}
Place $n$ points in the plane so that no three are on a line and no four
are on a circle. How many different distances must they determine? Every
circle centred at one of the points passes through at most three of the
others, so there are at least $(n-1)/3$ distinct distances. I prove that
the number $D$ of distinct distances satisfies $41n \le 108D + 32$ for
every $n \ge 2$. So $D > \frac{41}{108}n - \frac{3}{10}$, where
$\frac{41}{108} = \frac13 + \frac{5}{108} \approx 0.3796$, and
$D > \frac38 n$ for every $n \ge 65$. The proof first shows that a set with
few distances lies in a ring around its centre of mass. It then gives a
price to every circle around every point, in such a way that the prices have
a nonnegative total, while each single price obeys a local upper bound. The local bound is a finite check of integer inequalities. Two
separate exact programs have verified it, and the complete proof, with the
finite check, has been verified by the Lean~4 proof assistant.
\end{abstract}

\section{Introduction}

\subsection{The question}

For a finite set $P$ of points in the plane, let $D(P)$ be the number of
\emph{distinct} distances between pairs of its points: we list the distance
$|pq|$ for every pair $p \ne q$ and count how many different values occur.
A set of $n$ points has $\binom n2$ pairs, so $D(P) \le \binom n2$, and
for a typical set equality holds. The interesting question goes the other
way: how \emph{small} can $D(P)$ be? This is the distinct distances problem
of Erd\H{o}s.

The answer depends on what the set is allowed to look like.
Figure~\ref{fig:examples} shows three sets of $16$ points. The square grid
repeats each distance many times and has only $9$ distinct distances. The
vertices of a regular polygon have only $8$. A set with no special
structure has $\binom{16}{2} = 120$. Both small examples rely on structure:
the grid has many points on a common line, and the polygon has all its
points on a common circle.

\begin{figure}[t]
\centering
\includegraphics{figures/fig_examples.pdf}
\caption{Three sets of $16$ points and their numbers of distinct distances.
(a)~The $4 \times 4$ grid has $D = 9$; it contains three points on a line
(drawn). (b)~The regular $16$-gon has $D = 8$; all its points lie on one
circle. (c)~$16$ points in general position: no three on a line, no four
on a circle. Here every distance occurs once, so $D = 120$.}
\label{fig:examples}
\end{figure}

We say that $P$ is \emph{in general position} if no three points of $P$
are collinear and no four points of $P$ are concyclic (on one circle).
Let $h(n)$ be the smallest value of $D(P)$ over all sets $P$ of $n$ points
in general position. Erd\H{o}s asked whether $h(n)/n \to \infty$
\cite[p.~101, question~(9)]{E75}. This is Problem~98 in Bloom's collection
of Erd\H{o}s problems \cite{EPweb}.

\subsection{The easy bound \texorpdfstring{$n/3$}{n/3}}

Fix a point $p \in P$ and draw, for every distance $r$ that occurs in $P$,
the circle with centre $p$ and radius $r$ (Figure~\ref{fig:circles}).
Every other point $q$ of $P$ lies on one of these circles, the one
of radius $|pq|$. If four points of $P$ were on one of these circles, they
would be concyclic. So each circle holds at most three points of $P$, and
the $n-1$ other points need at least $(n-1)/3$ circles:
\[
  D(P) \;\ge\; \frac{n-1}{3}.
\]
Erd\H{o}s, Hickerson and Pach credit this bound to Szemer\'edi
\cite[p.~571]{EHP}.

\begin{figure}[t]
\centering
\includegraphics{figures/fig_circles_around_p.pdf}
\caption{The easy bound. Around a point $p$, every other point lies on a
circle centred at $p$ whose radius is one of the distances of the set. In
general position each such circle holds at most three points, so the
$n - 1$ other points need at least $(n-1)/3$ distances. In this example every drawn circle holds exactly three points, the most that general position
allows.}
\label{fig:circles}
\end{figure}

\subsection{The result}

\begin{theorem}\label{thm:main}
Let $P\subset\R^2$ be a set of $n\ge2$ points, no three collinear and no
four concyclic. Then
\[
  41n\le108\,D(P)+32,
  \qquad\text{and so}\qquad D(P)>\frac{41}{108}\,n-\frac3{10}.
\]
\end{theorem}

\begin{corollary}\label{cor:38}
Let $P$ be as in Theorem~\ref{thm:main}.
\begin{enumerate}
\item[(a)] If $n\ge65$, then $D(P)>\frac38n$.
\item[(b)] If $n\ge15$, then $D(P)>\bigl(\frac13+\frac1{40}\bigr)n$.
\item[(c)] For every fixed $A<\frac{41}{108}$ we have $D(P)>An$ for all
$n > \frac{3}{10}\big/\bigl(\frac{41}{108}-A\bigr)$, $n \ge 2$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a)~$\frac{41}{108}-\frac38=\frac1{216}$, and $\frac{65}{216}>\frac3{10}$.
(b)~$\frac{41}{108}-\frac13-\frac1{40}=\frac{23}{1080}$, and
$15\cdot\frac{23}{1080}>\frac3{10}$. (c)~The condition on $n$ says that
$\bigl(\frac{41}{108}-A\bigr)n>\frac3{10}$.
\end{proof}

For example, $10^4$ points in general position determine at least $3796$
distances; the easy bound gives $3333$.

\paragraph{Version 1.} Versions~1.0.0 to~1.0.2 of this paper proved
$D(P) > (\frac13+\frac1{40})n$ for $n \ge 10^4$ by a different method,
which works with the distribution of all pair distances. By
Corollary~\ref{cor:38}(b) the present theorem contains that result, with a
larger constant and without the condition $n \ge 10^4$. The old proof is
not repeated here; version~1.0.2 remains available \cite{v1}.

\subsection{Related work}

\paragraph{Growth of $h(n)/n$.} In December 2026 two computer-checked
proofs of $h(n)/n\to\infty$ were announced: a Lean development in the
GitHub repository of the user ThVerg \cite{ThVerg}, and a paper of Avezzano,
which presents a proposed written proof and a separate Lean proof by a
related route \cite{Av,AvLean}. I have compiled the first Lean proof, and
Lean reports that it uses only the standard axioms. I have not compiled the
second one. As far as I know, neither has been refereed. Such a theorem is stronger than
Theorem~\ref{thm:main} for all sufficiently large~$n$. The statements in
\cite{ThVerg,AvLean} do not say how large $n$ must be, and I am not aware
of an explicit threshold or growth rate. The contribution of the present
paper is an explicit bound for every $n\ge2$, with a larger coefficient
than the explicit linear bounds listed next.

\paragraph{Linear bounds.} Brass, Moser and Pach \cite[\S5.5]{BMP05} record
the bound $(n-1)/3$ and state that no improvement of the form
$(\frac13+\eps)n$ was known, both for sets with no four points on a circle
and for sets in general position. For sets with no three points collinear,
Erd\H{o}s reports an argument of Szemer\'edi that gives a point with at
least $\lfloor n/3\rfloor$ distances from it \cite[p.~101]{E75}. For sets in
general position, an argument of Weisenberg from September 2026, which uses
convex layers and a theorem of Altman, gives
$D(P)\ge\min\bigl(\lfloor\frac n2\rfloor,\lceil\frac{n-1}3\rceil+1\bigr)$
\cite{We}. Theorem~\ref{thm:main} gives a smaller number of distances than
this only for $n=6$, $8$ and $11$, and a larger one for every $n\ge36$. Since
November 2026 several authors have announced explicit improvements. I have
not checked their proofs, and as far as I know none of them has been
refereed.

Five of them assume only that no three points are collinear, so they allow
any number of points on a circle.
\begin{itemize}
\item \'Agoston and Bhowmick \cite{AB}: $D(P)\ge\lfloor n/3\rfloor+1$ for
$n\ge4$.
\item Bhowmick \cite{Bh}: $D(P)>(\frac13+\frac1{200})n$ for $n\ge4$. The
proof uses the comparison of sums of squared distances from version~1 of
this paper, and adds new arguments for circles with many points.
\item Puniru \cite{Pu}: $D(P)>0.345\,n$ for $n\ge4$ and $D(P)>0.35\,n$ for
$n\ge510\,000$, with computer-checked certificates.
\item The user mihai14feb \cite{Mi}: $D(P)\ge\frac{31}{90}(n-1)$, with a Lean
proof.
\item Leyva \cite{ML}: $D(P)>\frac4{11}(n-1)$ for $n\ge2$, with
computer-checked certificates.
\end{itemize}
The sixth one is stated for sets in general position:
$D(P)>\frac{13n-12}{36}$ for $n\ge2$ \cite{Iv}, with a proof of one page and
a Lean proof. It also starts from the fact that the points lie in an annulus
around their centroid. The proof needs only that no circle centred at a
point of $P$ contains four points of $P$, and that no perpendicular bisector
of two points of $P$ contains three.

Theorem~\ref{thm:main} does not contain these results, because their
hypotheses are weaker. For sets in general position its bound is larger
than those of \cite{ML}, \cite{Iv} and \cite{Mi} for every $n\ge2$, than that of
\cite{Bh} for $n\ge8$, and than $0.345\,n$ for $n\ge9$ and $0.35\,n$ for
$n\ge11$. It gives $D(P)>\lfloor n/3\rfloor+1$ for all $n\ge28$: indeed
$\frac{41n-32}{108}\ge\frac n3+1$ holds for $5n\ge140$, with equality only
for $n=28$, which is not a multiple of~$3$ (Figure~\ref{fig:bounds}).

\paragraph{The bound $\lfloor n/2\rfloor$.} Szemer\'edi conjectured that
$D(P)\ge\lfloor n/2\rfloor$ if no three points are collinear; see
\cite{Bh}. For sets in general position, his conjecture
$D(P)\ge\frac{n-1}2$ is recorded in \cite[p.~571]{EHP}. The first bound would be at least as strong as Theorem~\ref{thm:main} for
every $n\ge2$. Computer-assisted proofs have been announced for $n\le23$
\cite{Pu} and $n\le25$ \cite{ML}. A working paper in \cite{Pu} proposes a
proof for all sufficiently large $n$, without a value for how large. For
sets in general position, computer-assisted proofs have been announced that
$h(n)=n-2$ for $3\le n\le7$ \cite{Sa}, and for $h(8)=6$ and $h(9)=7$
\cite{Nine}.

\paragraph{Upper bounds.} In the other direction, $h(n)\le
n e^{O(\sqrt{\log n})}$ by a construction of Erd\H{o}s, F\"uredi, Pach and
Ruzsa \cite{EFPR93}. Without the general position hypothesis the minimum of
$D(P)$ lies between $cn/\log n$, by the theorem of Guth and Katz \cite{GK},
and $Cn/\sqrt{\log n}$, attained by the square lattice.

\begin{figure}[t]
\centering
\includegraphics{figures/fig_bounds.pdf}
\caption{Explicit lower bounds for the number of distinct distances of $n$
points in general position, drawn as the excess over $n/3$. The lines show
the bounds as real numbers, and the dots show the bound
$\lfloor n/3\rfloor+1$ of \cite{AB}. The bounds of \cite{Pu} and \cite{Mi} are
not drawn. All bounds shown except those of Theorem~\ref{thm:main} and \cite{Iv} hold without
the condition on circles.}
\label{fig:bounds}
\end{figure}

\subsection{How the proof works}\label{sec:overview}

The proof is by contradiction. We assume that
$D\le\frac{41}{108}n-\frac3{10}$.

\paragraph{Step 1: few distances leave few empty slots.} Think of every
distance $t$ of the set as three ``slots'' on the circle of radius $t$
around a point $p$. The $n-1$ other points fill $n-1$ of the $3D$ slots, so
$Q=3D-(n-1)$ slots around $p$ stay empty. This number is the same for every
point $p$. If $D$ is close to $n/3$, then $Q$ is a small fraction of $n$.

\paragraph{Step 2: the set lies in a ring.} The sum of the squared
distances from $p$ to the other points is $n|p|^2+S$, where $|p|$ is the
distance from $p$ to the centroid (the centre of mass) and $S$ does not
depend on $p$. If all slots around $p$ were full, the same sum would be
three times the sum of the squares of all distances, which also does not
depend on $p$. So if there were no empty slots, all points would be at the
same distance from the centroid. With few empty slots the points are at
nearly the same distance: there is a radius $\rho$ with
$\frac23\rho\le|p|\le\rho$ for all $p\in P$. Sections~\ref{sec:centroid}
and~\ref{sec:annulus} prove this. The fraction $\frac23$ needs a good bound
for the largest distance, and for this we look closely at the points where
the largest distance occurs.

\paragraph{Step 3: prices with a nonnegative total.} We give a price to
every circle around every point. The price is a sum over the points on the
circle and over the pairs of points on the circle. Section~\ref{sec:prices}
shows that the sum of all prices is at least $0$, for a large family of
price tables. This step uses that two points of $P$ are the base of at most
two isosceles triangles with apex in $P$, and that the two apexes determine
the base.

\paragraph{Step 4: a local bound.} For one suitable price table,
Section~\ref{sec:local} proves an upper bound for the price of each single
circle. The ring from Step~2 is cut into eleven thin rings, and the
distances into $180$ short intervals. In each of the $11\cdot180$ cases the
bound follows from finitely many inequalities between integers, which a
computer checks.

\paragraph{Step 5: adding up.} Section~\ref{sec:sum} sums the local bounds
over all circles. The sum shows that $D>\frac{41}{108}n-\frac{61}{200}$. Since $41n-108D$ is an integer,
this gives $41n-108D\le32$, which contradicts the assumption.

\paragraph{Reading guide.} Sections~\ref{sec:setup}--\ref{sec:prices}
and~\ref{sec:sum} need only plane geometry and sums, and they are proved
completely on paper. Section~\ref{sec:local} reduces the local bound to one
finite statement, Proposition~\ref{prop:finite}, which is the only step
that uses a computer. Section~\ref{sec:verify} describes how it was
checked. Appendix~\ref{app:notation} lists the notation.

\section{Empty slots and isosceles triangles}\label{sec:setup}

Throughout, $P\subset\R^2$ is a set of $n\ge2$ points in general position,
$R$ is the set of distances determined by $P$ (all positive), and $D=|R|$. For $z\in P$
and $t\in R$ let $P_t(z)$ be the set of points of $P$ at distance $t$ from
$z$, and $d_t(z)=|P_t(z)|$. We call the pair $(z,t)$, together with the set
$P_t(z)$, a \emph{shell} with centre $z$. A shell can be empty. Four points
of $P_t(z)$ would be concyclic, so $d_t(z)\le3$. Every point of $P$ other
than $z$ is in one shell with centre $z$, so for every $z\in P$
\begin{equation}\label{eq:Q}
  \sum_{t\in R}d_t(z)=n-1,\qquad
  \sum_{t\in R}\bigl(3-d_t(z)\bigr)=3D-n+1=:Q .
\end{equation}
In particular $Q\ge0$, which is the easy bound. The number $Q$ counts the
empty slots around each point.

\paragraph{Isosceles triangles.} A \emph{pair} is an unordered pair of
distinct points of $P$. For a pair $e=\{a,b\}$ let $\bis(e)$ be the
perpendicular bisector of $a$ and $b$, and let $\alpha(e)$ be the number of
points of $P$ on $\bis(e)$. These points are the apexes of the isosceles
triangles with base $e$. No three points of $P$ are collinear, so
$\alpha(e)\le2$ (Figure~\ref{fig:isosceles}(a)). Let $\cD$ be the set of
pairs $e$ with $\alpha(e)=2$, and for $e\in\cD$ let $\kappa(e)$ be the pair
of its two apexes. The next lemma says that the two apexes determine the
base.

\begin{figure}[t]
\centering
\includegraphics{figures/fig_isosceles.pdf}
\caption{(a)~The apexes $z,z'$ of the isosceles triangles with base $ab$
lie on the perpendicular bisector of $ab$, so there are at most two.
(b)~Lemma~\ref{lem:kappa}. If the pairs $f=\{a,\sigma a\}$ and
$g=\{b,\sigma b\}$ both have the apexes $z,z'$, then both are symmetric
about the line $\ell=zz'$, and the point $c$ where the bisector of $ab$
meets $\ell$ is equidistant from all four points.}
\label{fig:isosceles}
\end{figure}

\begin{lemma}\label{lem:kappa}
The map $\kappa$ is injective on $\cD$.
\end{lemma}

\begin{proof}
Let $f\ne g$ in $\cD$ have the same two apexes $z,z'$, and let $\ell$ be the
line $zz'$. Then $\bis(f)=\bis(g)=\ell$. Let $\sigma$ be the reflection in
$\ell$. Then $f=\{a,\sigma a\}$ and $g=\{b,\sigma b\}$ for some $a,b\in P$
on the same side of $\ell$, and $a\ne b$ because $f\ne g$. So
$a,\sigma a,b,\sigma b$ are four different points. If the line $ab$ is
perpendicular to $\ell$, all four points lie on it, which general position
excludes. Otherwise $\bis(a,b)$ is not parallel to $\ell$ and meets $\ell$
in a point $c$, and $|ca|=|cb|=|c\,\sigma a|=|c\,\sigma b|$. Then four
points of $P$ lie on one circle, which general position also excludes.
\end{proof}

\paragraph{Counting pairs in shells.} A point $z$ is an apex of the pair
$\{a,b\}$ if $a$ and $b$ lie in a common shell with centre $z$, and
conversely. So every pair $e$ is contained in $\alpha(e)$ shells. Every
ordered pair $(z,a)$ of distinct points gives one shell with centre $z$ that contains $a$. Hence
\begin{equation}\label{eq:count}
  \sum_{z,t}d_t(z)=\sum_e 2,\qquad
  \sum_{z,t}\binom{d_t(z)}2=\sum_e\alpha(e),
\end{equation}
where $z$ runs over $P$, $t$ over $R$, and $e$ over all pairs. Since
$d(3-d)=2d-2\binom d2$, we get
\begin{equation}\label{eq:d3d}
  \sum_{z,t}d_t(z)\bigl(3-d_t(z)\bigr)=2\sum_e\bigl(2-\alpha(e)\bigr).
\end{equation}

\section{The centroid and the largest distance}\label{sec:centroid}

Translate $P$ so that its centroid is the origin $o$, that is,
$\sum_{p\in P}p=0$, and put $S=\sum_{p\in P}|p|^2$. For $z\in P$, expanding
$|z-q|^2=|z|^2-2\ip zq+|q|^2$ gives
\begin{equation}\label{eq:parallel}
  \sum_{q\in P}|z-q|^2=n|z|^2+S .
\end{equation}
If we group the points $q$ by their distance from $z$, the same sum is
\begin{equation}\label{eq:radial}
  \sum_{t\in R}d_t(z)\,t^2
  =3\sum_{t\in R}t^2-\sum_{t\in R}\bigl(3-d_t(z)\bigr)t^2 .
\end{equation}

\begin{lemma}\label{lem:rho}
The number $3\sum_{t\in R}t^2-S$ is positive. Define $\rho>0$ by
\begin{equation}\label{eq:rho}
  n\rho^2=3\sum_{t\in R}t^2-S .
\end{equation}
Then for every $z\in P$
\begin{equation}\label{eq:deficit}
  \sum_{t\in R}\bigl(3-d_t(z)\bigr)t^2=n\bigl(\rho^2-|z|^2\bigr),
\end{equation}
and in particular $|z|\le\rho$.
\end{lemma}

\begin{proof}
By \eqref{eq:parallel} and \eqref{eq:radial}, $n|z|^2+S\le3\sum_tt^2$ for
every $z$. Summing over $z$ gives $2nS\le3n\sum_tt^2$, so
$3\sum_tt^2-S\ge S$, and $S>0$ because $P$ has at least two points.
Equation \eqref{eq:deficit} follows from \eqref{eq:parallel},
\eqref{eq:radial} and \eqref{eq:rho}. Its left side is nonnegative, so
$|z|\le\rho$.
\end{proof}

So all points lie in the disk of radius $\rho$ around $o$, and
\eqref{eq:deficit} says that a point far from the boundary of this disk
must have many empty slots, or empty slots at large distances. To use this
we need a bound for the largest distance $\delta=\max R$. The disk gives
$\delta\le2\rho$. We need a little more.

\paragraph{What the next lemma says.} Call $p,q\in P$ \emph{diameter
neighbours} if $|pq|=\delta$. If every point with a diameter neighbour had
three of them, there would be no empty slot at the distance $\delta$ around
these points. The lemma excludes this (Figure~\ref{fig:diameter}).

\begin{figure}[t]
\centering
\includegraphics{figures/fig_diameter.pdf}
\caption{Lemma~\ref{lem:endpoint}. (a)~A point $x$ with three diameter
neighbours $a,b,c$. (b)~All points of $P$ are at distance at most $\delta$
from $x$, $a$ and $c$, so they lie in the shaded region. The circle of
radius $\delta$ around the middle point $b$ meets this region only in $x$,
so $x$ is the only diameter neighbour of $b$.}
\label{fig:diameter}
\end{figure}

\begin{lemma}\label{lem:endpoint}
Some point of $P$ has one or two diameter neighbours.
\end{lemma}

\begin{proof}
Let $x$ be a point with at least one diameter neighbour. If it has at most
two, we are done. Otherwise it has three; call them $a,b,c$, where
$|ac|$ is the largest of the distances $|ab|,|bc|,|ac|$. Use coordinates in
which $x$ is the origin (only in this proof), and put
\[
 r=\delta^2=|a|^2=|b|^2=|c|^2,\quad
 f=\ip ab,\quad g=\ip bc,\quad h=\ip ac .
\]
Since $|a-b|^2=2r-2f$, and similarly for the other pairs, the choice of
$a,c$ gives $h\le f$ and $h\le g$. The three points are different, so
$f<r$ and $g<r$. Also $|ac|\le\delta$ gives $2r-2h\le r$, so $h\ge r/2>0$.
Put
\[
  E=r^2-h^2,\qquad A=rf-hg,\qquad C=rg-hf .
\]
Then $E>0$. Also $A\ge rh-hg=h(r-g)>0$, and in the same way $C>0$. Since
$E>0$, the vectors $a$ and $c$ are linearly independent, and
\begin{equation}\label{eq:planar}
  E\,b=A\,a+C\,c ,
\end{equation}
because both sides have the same inner products with $a$ and with $c$: for
$a$ we have $Ar+Ch=r^2f-h^2f=Ef$, and for $c$ we have
$Ah+Cr=r^2g-h^2g=Eg$. The inner product of \eqref{eq:planar} with $b$ is
$Er=Af+Cg<(A+C)r$, so $E<A+C$.

Now let $z\in P$ be a diameter neighbour of $b$. From $|z-b|^2=r$ we get
$2\ip zb=|z|^2$. From $|z-a|^2\le r$ and $|z-c|^2\le r$ we get
$2\ip za\ge|z|^2$ and $2\ip zc\ge|z|^2$. The inner product of
\eqref{eq:planar} with $2z$ gives
\[
  E|z|^2=2A\ip za+2C\ip zc\ge(A+C)|z|^2 .
\]
Since $E<A+C$, this forces $z=0$, that is, $z=x$. So $b$ has only one diameter neighbour.
\end{proof}

\begin{lemma}\label{lem:diam}
Every distance $t\in R$ satisfies $t\le\dfrac{2n}{n+1}\,\rho$.
\end{lemma}

\begin{proof}
It is enough to consider $t=\delta$. If $\delta\le\rho$ the claim holds
because $2n\ge n+1$. Let $\delta>\rho$. By Lemma~\ref{lem:endpoint} there is a
point $z$ with $1\le d_\delta(z)\le2$. Let $q$ be a diameter neighbour of
$z$. Then $|z|\ge\delta-|q|\ge\delta-\rho>0$. The term $t=\delta$ of
\eqref{eq:deficit} is at least $\delta^2$, and all terms are nonnegative, so
\[
  \delta^2\le n\bigl(\rho^2-|z|^2\bigr)
  \le n\bigl(\rho^2-(\delta-\rho)^2\bigr)=n(2\delta\rho-\delta^2).
\]
Dividing by $\delta$ gives $(n+1)\delta\le2n\rho$.
\end{proof}

\section{The annulus}\label{sec:annulus}

\begin{proposition}\label{prop:annulus}
If $D\le\frac{41}{108}n-\frac14$, then $\frac23\rho\le|z|\le\rho$ for every
$z\in P$.
\end{proposition}

\begin{proof}
The upper bound is in Lemma~\ref{lem:rho}. By assumption
$Q=3D-n+1\le\frac5{36}n+\frac14$. In \eqref{eq:deficit} we bound every
$t^2$ by Lemma~\ref{lem:diam} and use \eqref{eq:Q}:
\[
  n\bigl(\rho^2-|z|^2\bigr)
  \le Q\Bigl(\frac{2n\rho}{n+1}\Bigr)^2
  \le\frac{\bigl(\frac5{36}n+\frac14\bigr)4n}{(n+1)^2}\;n\rho^2
  =\frac{\frac59n^2+n}{(n+1)^2}\;n\rho^2\le\frac59\,n\rho^2 .
\]
The last step holds because $\frac59(n+1)^2=\frac59n^2+\frac{10}9n+\frac59$.
So $|z|^2\ge\frac49\rho^2$.
\end{proof}

\paragraph{Units and rings.} From now on we assume, for a contradiction,
that
\begin{equation}\label{eq:assume}
  D\le\frac{41}{108}n-\frac3{10},
\end{equation}
so Proposition~\ref{prop:annulus} applies. Scaling $P$ changes neither $D$
nor general position, so we also assume $\rho=90$. Then
\[
  60\le|z|\le90\quad(z\in P),\qquad 0<t\le180\quad(t\in R).
\]
We cut the annulus into eleven rings with the edges
\[
  (g_0,\dots,g_{11})=(60,63,66,69,72,75,78,81,84,87,89,90)
\]
(Figure~\ref{fig:rings}). For $z\in P$ let $j(z)\in\{0,\dots,10\}$ be the
index with $g_{j(z)}\le|z|<g_{j(z)+1}$, and $j(z)=10$ if $|z|=90$. For
$0<t\le180$ let $i(t)=\min(\lfloor t\rfloor,179)$. So
$g_{j(z)}\le|z|\le g_{j(z)+1}$ and $i(t)\le t\le i(t)+1$ always hold.

\begin{figure}[t]
\centering
\includegraphics{figures/fig_rings.pdf}
\caption{(a)~The annulus $\frac23\rho\le|z|\le\rho$ of
Proposition~\ref{prop:annulus}, with its eleven rings. The points only illustrate the annulus. (b)~The ring edges in the units with $\rho=90$.}
\label{fig:rings}
\end{figure}

\section{Prices with a nonnegative total}\label{sec:prices}

\subsection{The two offsets of a pair}

For a pair $\{a,b\}$ let $\ell(a,b)$ be the distance from the centroid $o$
to the line $ab$, and let $h(a,b)$ be the distance from $o$ to $\bis(a,b)$
(Figure~\ref{fig:shell}(b)).

\begin{figure}[t]
\centering
\includegraphics{figures/fig_shell.pdf}
\caption{(a)~A shell with centre $z$ and three points $a,b,c$. The three
arms join $z$ to the points; the three bases join the points to each other.
The dashed line through $z$ and $o$ separates the two sides. (b)~The two
offsets of a pair: $\ell(a,b)$ is the distance from $o$ to the line $ab$,
and $h(a,b)$ is the distance from $o$ to the perpendicular bisector.}
\label{fig:shell}
\end{figure}

\begin{lemma}\label{lem:offsets}
Let $u=|a|$, $v=|b|$ and $t=|ab|$. Then
\[
  h(a,b)=\frac{|u^2-v^2|}{2t},\qquad
  4t^2\,\ell(a,b)^2=2(u^2+v^2)t^2-t^4-(u^2-v^2)^2 ,
\]
and both offsets are at most $90$.
\end{lemma}

\begin{proof}
The bisector is the line $\{x:2\ip x{a-b}=u^2-v^2\}$, which gives the
formula for $h$. Let $m$ be the midpoint of $ab$. The component of the
vector $m$ along $ab$ has length $h(a,b)$ and the component perpendicular to
$ab$ has length $\ell(a,b)$, so
$\ell^2+h^2=|m|^2=\frac12(u^2+v^2)-\frac14t^2$. Multiplying by $4t^2$ gives
the second formula. Finally $\ell(a,b)\le|a|\le90$, and $|u-v|\le t$ gives
$h(a,b)\le\frac12(u+v)\le90$.
\end{proof}

If $e=\{a,b\}\in\cD$ has the apexes $\kappa(e)=\{u,v\}$, then $\bis(a,b)$ is the line
$uv$ (Figure~\ref{fig:match}). So
\begin{equation}\label{eq:match}
  h(e)=\ell(\kappa(e))\qquad(e\in\cD).
\end{equation}

\begin{figure}[t]
\centering
\includegraphics{figures/fig_match.pdf}
\caption{The bisector offset of a pair $\{a,b\}$ with two apexes $u,v$ is
the line offset of the pair $\{u,v\}$, because the bisector of $ab$ is the
line $uv$.}
\label{fig:match}
\end{figure}

\subsection{Price tables}

A \emph{price table} consists of the following numbers, for
$0\le j,k\le10$ and $0\le i\le179$.
\begin{itemize}
\item \emph{Pair weights} $W_{jk}(i)\ge0$ with $W_{jk}(i)=W_{kj}(i)$ and
$W_{jk}(0)\ge W_{jk}(1)\ge\dots\ge W_{jk}(179)$.
\item \emph{Transfers} $A_{jk}(i)$, of any sign, with
$A_{jk}(i)=-A_{kj}(i)$.
\item \emph{Offset prices} $0\le y_0\le y_1\le\dots\le y_{100}$. For
$0\le x\le90$ put $y(x)=y_m$ with $m=\lfloor\frac{10}9x\rfloor$. So $y$ is a
nondecreasing step function with steps of width $\frac9{10}$, and
$y(x)\le y_{100}$.
\end{itemize}
For distinct $a,b\in P$ put
\[
  w(a,b)=W_{j(a)j(b)}\bigl(i(|ab|)\bigr),\qquad
  f(a,b)=A_{j(a)j(b)}\bigl(i(|ab|)\bigr),
\]
so $w(a,b)=w(b,a)$ and $f(a,b)=-f(b,a)$. The price of the arm from $z$ to
$a$ is
\[
  \arm(z,a)=w(z,a)+f(z,a)+y(h(z,a))-y(\ell(z,a)),
\]
and the \emph{price of the shell} $(z,t)$ with $d=d_t(z)$ is
\begin{equation}\label{eq:price}
  \ch(z,t)=\sum_{a\in P_t(z)}\arm(z,a)
  -\sum_{\{a,b\}\subset P_t(z)}w(a,b)+y_{100}\,d(3-d).
\end{equation}
The second sum has one term for each unordered pair of distinct points
$a,b\in P_t(z)$.

\paragraph{What the next proposition says.} Each pair of points is an arm
twice, once from each end, and a base at most twice. So the weights $w$
that are paid for arms are not less than the weights that are returned for
bases. A transfer moves price from one end of a pair to the other, and the
two ends cancel. The offset prices are controlled by the injection
$\kappa$.

\begin{proposition}\label{prop:total}
For every price table, $\displaystyle\sum_{z\in P}\sum_{t\in R}\ch(z,t)\ge0$.
\end{proposition}

\begin{proof}
Each ordered pair $(z,a)$ of distinct points is an arm in one shell, so
each unordered pair $e$ contributes two arms. Their transfers cancel. By
\eqref{eq:count} the pair $e$ is a base in $\alpha(e)$ shells. With
\eqref{eq:d3d} the total is
\[
  \sum_e\Bigl[\bigl(2-\alpha(e)\bigr)w(e)
  +2\Bigl(y(h(e))-y(\ell(e))+y_{100}\bigl(2-\alpha(e)\bigr)\Bigr)\Bigr].
\]
Here $(2-\alpha(e))w(e)\ge0$. It remains to show that
\begin{equation}\label{eq:offsum}
  \sum_e\bigl(y_{100}-y(\ell(e))\bigr)\;\ge\;
  \sum_e\Bigl(y_{100}-y(h(e))-y_{100}\bigl(2-\alpha(e)\bigr)\Bigr).
\end{equation}
If $\alpha(e)\le1$, the term of $e$ on the right is at most $-y(h(e))\le0$.
If $\alpha(e)=2$, it is $y_{100}-y(h(e))=y_{100}-y(\ell(\kappa(e)))$ by
\eqref{eq:match}. So the right side is at most
$\sum_{e\in\cD}\bigl(y_{100}-y(\ell(\kappa(e)))\bigr)$. By
Lemma~\ref{lem:kappa} the pairs $\kappa(e)$ are all different, and all terms on the left side of \eqref{eq:offsum} are
nonnegative. So this sum is at most the left side.
\end{proof}

\section{The local bound}\label{sec:local}

\subsection{Statement}

Besides the price table we use constants
\[
  T=\frac{37\,962\,963}{10^8},\qquad \mu=\frac{6\,413\,896}{10^8},\qquad
  q=\frac5{36},
\]
and for each ring $j$ two numbers $\eta_j\ge0$ and $\nu_j$, listed in
Table~\ref{tab:cells}. For a ring $j$, a number $d\in\{0,1,2,3\}$, and real
numbers $u,t$, put
\begin{equation}\label{eq:moment}
\begin{split}
  M_j(u,t,d)={}&Td+\mu\Bigl((6-d)\frac{t^2}{90^2}-2d\Bigr)\\
  &+\eta_j\Bigl(d\Bigl(1-\frac{u^2}{90^2}\Bigr)-(3-d)\frac{t^2}{90^2}\Bigr)
  +\nu_j\bigl(q\,d-(3-d)\bigr).
\end{split}
\end{equation}
These terms are chosen because we can compute their sums over $t\in R$ with
the identities of Sections~\ref{sec:setup} and~\ref{sec:centroid}; this is
done in Section~\ref{sec:sum}.

\begin{proposition}[local bound]\label{prop:local}
Assume \eqref{eq:assume} and $\rho=90$. There is a price table such that every shell $(z,t)$, $z\in P$, $t\in R$,
satisfies
\[
  M_{j(z)}\bigl(|z|,t,d_t(z)\bigr)+\ch(z,t)\le1 .
\]
\end{proposition}

The price table is the file \texttt{shell-bound-refined.json} that
accompanies this paper (Section~\ref{sec:verify}). All its entries are
integers divided by $10^8$. The integers are stored under the keys
\texttt{W}, \texttt{A} (for the pairs $j\le k$ in lexicographic order) and
\texttt{Y}. The file also contains the constants
$\texttt{T}=10^8T$, $\texttt{M}=-10^8\mu$, $\texttt{H}=(-10^8\eta_j)_j$ and
$\texttt{V}=(10^8\nu_j)_j$. Figure~\ref{fig:tables} shows the pair weights
and the offset prices; the transfers have absolute value at most $0.095$.

\begin{figure}[t]
\centering
\includegraphics{figures/fig_tables.pdf}
\caption{The price table. (a)~The pair weights $W_{jk}$ as functions of the
length, for all $66$ pairs of rings (grey), with three of them highlighted.
(b)~The offset price $y$.}
\label{fig:tables}
\end{figure}

\subsection{The finite statement}

Fix a ring $j$ for the centre and a length interval $[i,i+1]$. A shell
with centre $z$ in ring $j$ and $t\in[i,i+1]$ has at most three points, and
each of them is in some ring $k$. By the triangle inequality for the
triangle $o,z,a$, only rings $k$ with
\begin{equation}\label{eq:feasible}
  g_j\le g_{k+1}+i+1,\qquad g_k\le g_{j+1}+i+1,\qquad i\le g_{j+1}+g_{k+1}
\end{equation}
can occur. We call these rings \emph{feasible} for $(j,i)$. We compare the
price of the shell with a price that depends only on the rings of its
points and on the sides of the line $zo$ on which they lie. For this we
need, for all feasible $k,l$ and for $\sigma\in\{1,-1\}$:
\begin{itemize}
\item numbers $-1\le x_k^-\le x_k^+\le1$, which will enclose the cosine of the
angle at $z$ between $zo$ and the arm;
\item indices $m_k^+,m_k^-\in\{0,\dots,100\}$, which will bound the steps of
$y$ for the two offsets of the arm;
\item indices $s_{kl}^\sigma\in\{0,\dots,179\}$, which will bound the
length interval of a base, where $\sigma=1$ means that its two points are
on the same side of the line $zo$, and $\sigma=-1$ that they are on
opposite sides;
\item real numbers $\beta_0,\beta_1,\beta_2,\beta_3$, the \emph{budgets}.
\end{itemize}
For $u,t>0$ and $v\ge0$ let
\[
  \varphi(u,t,v)=\frac{u^2+t^2-v^2}{2ut}.
\]
By the law of cosines this is the cosine of the angle at $z$ in a triangle
$o,z,a$ with $|z|=u$, $|za|=t$ and $|a|=v$. Consider the following
conditions.

\begin{enumerate}
\item[(C1)] \emph{Cosines.} For each feasible $k$: either $x_k^+=1$, or
$i\ge1$ and $\varphi(u,t,g_k)\le x_k^+$ for all $u\in\{g_j,g_{j+1}\}$ and
$t\in\{i,i+1\}$. And either $x_k^-=-1$, or $i\ge1$ and for both
$(r;r_0,r_1)=(g_j;i,i+1)$ and $(r;r_0,r_1)=(i;g_j,g_{j+1})$ we have
\[
  \varphi(r,r_0,g_{k+1})\ge x_k^-,\qquad\varphi(r,r_1,g_{k+1})\ge x_k^-,
\]
and $r^2(x_k^-)^2\le r^2-g_{k+1}^2$ in case $r_0\le r\,x_k^-\le r_1$.
\item[(C2)] \emph{Offsets.} For each feasible $k$: either $m_k^+=100$, or
$i\ge1$ and
\[
  \max\bigl(g_{j+1}^2-g_k^2,\;g_{k+1}^2-g_j^2\bigr)
  <2i\cdot\tfrac9{10}(m_k^++1).
\]
And either $m_k^-=0$, or $i\ge1$ and
\[
  4t^2\bigl(\tfrac9{10}m_k^-\bigr)^2\le2(u^2+v^2)t^2-t^4-(u^2-v^2)^2
\]
for all $u\in\{g_j,g_{j+1}\}$, $v\in\{g_k,g_{k+1}\}$, $t\in\{i,i+1\}$.
\item[(C3)] \emph{Bases.} For all feasible $k,l$ and each $\sigma$, with
$s=s_{kl}^\sigma$: $s=179$, or $g_{k+1}+g_{l+1}<s+1$, or $2(i+1)<s+1$, or
\begin{equation}\label{eq:corners}
  xx'+\sigma\sqrt{(1-x^2)(1-x'^2)}>1-\frac{(s+1)^2}{2(i+1)^2}
\end{equation}
for all $x\in\{x_k^-,x_k^+\}$ and $x'\in\{x_l^-,x_l^+\}$. In the last case,
if $\sigma=-1$, we also require $x_k^-+x_l^->0$ or $x_k^++x_l^+<0$.
\item[(C4)] \emph{Budgets.} For $d=0,1,2,3$ and all
$u\in\{g_j,g_{j+1}\}$, $t\in\{i,i+1\}$,
\[
  M_j(u,t,d)+y_{100}\,d(3-d)+\beta_d\le1 .
\]
\item[(C5)] \emph{Prices.} Put
$\hat a_k=W_{jk}(i)+A_{jk}(i)+y_{m_k^+}-y_{m_k^-}$ and
$\hat b_{kl}^\sigma=W_{kl}(s_{kl}^\sigma)$. Then $0\le\beta_0$, and for all
feasible $k,l,m$ and all $\sigma,\tau\in\{1,-1\}$
\begin{align*}
  \hat a_k&\le\beta_1,\\
  \hat a_k+\hat a_l-\hat b_{kl}^\sigma&\le\beta_2,\\
  \hat a_k+\hat a_l+\hat a_m
   -\hat b_{kl}^\sigma-\hat b_{km}^\tau-\hat b_{lm}^{\sigma\tau}&\le\beta_3 .
\end{align*}
\end{enumerate}

\begin{proposition}[finite check]\label{prop:finite}
For the price table in \texttt{shell-bound-refined.json}, the conditions
on a price table in Section~\ref{sec:prices} hold, and for each of the $11\cdot180=1980$ pairs $(j,i)$ there are numbers
$x_k^\pm,m_k^\pm,s_{kl}^\sigma,\beta_d$ that satisfy \textup{(C1)--(C5)}.
\end{proposition}

This is a statement about finitely many explicit rational numbers (the
square root in \eqref{eq:corners} is removed by comparing signs and
squares). It is proved by computer; see Section~\ref{sec:verify}. The rest
of this section is a proof on paper that Proposition~\ref{prop:finite}
implies Proposition~\ref{prop:local}.

\subsection{From the finite statement to the local bound}

Let $(z,t)$ be a shell with $j(z)=j$ and $i(t)=i$, and let $a\in P_t(z)$ be
in ring $k$. Put $u=|z|$ and $v=|a|$. So
\[
  u\in[g_j,g_{j+1}],\qquad t\in[i,i+1],\ t>0,\qquad v\in[g_k,g_{k+1}],
\]
and $k$ is feasible. Let $x=\varphi(u,t,v)\in[-1,1]$ be the cosine of the
angle between $zo$ and $za$.

\begin{lemma}\label{lem:cos}
Condition \textup{(C1)} implies $x_k^-\le x\le x_k^+$.
\end{lemma}

\begin{proof}
\emph{Upper bound.} Let $x_k^+<1$ and write $X=x_k^+$. The function
$G(u,t)=u^2+t^2-g_k^2-2utX$ is a convex quadratic polynomial in $u$ for
fixed $t$, and in $t$ for fixed $u$. So its maximum over the rectangle
$[g_j,g_{j+1}]\times[i,i+1]$ is attained at a corner, where (C1) says
$G\le0$. So $G(u,t)\le0$, and since $v\ge g_k$ we get
$\varphi(u,t,v)\le\varphi(u,t,g_k)\le X$.

\emph{Lower bound.} Let $x_k^->-1$ and write $X=x_k^-$ and
$F(u,t)=u^2+t^2-2utX$. Since $v\le g_{k+1}$, it is enough to show
$F(u,t)\ge g_{k+1}^2$ on the rectangle. First consider the edge
$u=g_j$. As a function of $t$, $F$ is a quadratic polynomial with leading
coefficient $1$ and vertex $t=g_jX$, where its value is $g_j^2(1-X^2)$. Its
minimum over $[i,i+1]$ is attained at an end or, if the vertex is in the
interval, at the vertex. In all cases (C1) gives $F\ge g_{k+1}^2$. In the
same way $F\ge g_{k+1}^2$ on the edge $t=i$. Now let $(u,t)$ be any point of
the rectangle. Multiply it by the largest $\lambda\le1$ for which
$\lambda u=g_j$ or $\lambda t=i$. Then $(\lambda u,\lambda t)$ is on one of
the two edges, and
$F(u,t)=\lambda^{-2}F(\lambda u,\lambda t)\ge g_{k+1}^2$.
\end{proof}

\begin{lemma}\label{lem:armbound}
Condition \textup{(C2)} implies $\arm(z,a)\le\hat a_k$.
\end{lemma}

\begin{proof}
By definition $w(z,a)=W_{jk}(i)$ and $f(z,a)=A_{jk}(i)$. We show
$y(h(z,a))\le y_{m_k^+}$ and $y(\ell(z,a))\ge y_{m_k^-}$. The first
inequality holds if $m_k^+=100$. Otherwise Lemma~\ref{lem:offsets} and
$t\ge i\ge1$ give
\[
  h(z,a)=\frac{|u^2-v^2|}{2t}
  \le\frac{\max(g_{j+1}^2-g_k^2,\,g_{k+1}^2-g_j^2)}{2i}
  <\tfrac9{10}(m_k^++1),
\]
so $h(z,a)$ is in step $m_k^+$ of $y$ or in an earlier one. The second
inequality holds if $m_k^-=0$. Otherwise consider
\[
  2(u^2+v^2)t^2-t^4-(u^2-v^2)^2-4t^2\bigl(\tfrac9{10}m_k^-\bigr)^2 .
\]
In each of the variables $u^2$, $v^2$, $t^2$ separately this is a quadratic
polynomial with leading coefficient $-1$, so it is concave, and its
minimum over the box is attained at a corner. By (C2) it is nonnegative at
the corners. So it is nonnegative at $(u,v,t)$, and Lemma~\ref{lem:offsets}
gives $\ell(z,a)\ge\frac9{10}m_k^-$.
\end{proof}

For each point of the shell choose a side of the line $zo$ that contains
it; for a point on the line, choose any one of the two.

\begin{lemma}\label{lem:base}
Let $a,b\in P_t(z)$ be distinct points in the rings $k,l$, and let
$\sigma=1$ if they have the same side and $\sigma=-1$ otherwise. Conditions
\textup{(C1)} and \textup{(C3)} imply $w(a,b)\ge\hat b_{kl}^\sigma$.
\end{lemma}

\begin{proof}
Let $s=s_{kl}^\sigma$. The weight $W_{kl}$ is nonincreasing, so it is
enough to show that the index $i(|ab|)$ is at most $s$. This holds if
$s=179$. Otherwise it is enough to show $|ab|<s+1$. This follows from
$|ab|\le|a|+|b|\le g_{k+1}+g_{l+1}$ in the second case of (C3), and from
$|ab|\le2t\le2(i+1)$ in the third case. In the last case let
$\theta,\theta'\in[0,\pi]$ be the angles between $zo$ and the arms $za$,
$zb$. The angle between the two arms has the cosine
$\cos(\theta-\sigma\theta')$, so
\begin{equation}\label{eq:chord}
  |ab|^2=2t^2\bigl(1-\cos(\theta-\sigma\theta')\bigr).
\end{equation}
By Lemma~\ref{lem:cos}, $\theta$ is in the interval
$[\arccos x_k^+,\arccos x_k^-]$ and $\theta'$ is in
$[\arccos x_l^+,\arccos x_l^-]$. The left side of \eqref{eq:corners} is the
value of $\cos(\theta-\sigma\theta')$ at a corner of this rectangle. We
claim that $\cos(\theta-\sigma\theta')$ has its minimum over the rectangle at
a corner.

For $\sigma=1$, the function $|\theta-\theta'|$ is convex, so it has its
maximum at a corner. Its values are in $[0,\pi]$, where the cosine is
decreasing.

For $\sigma=-1$, the sum $\theta+\theta'$ takes its smallest value at the
corner $(x_k^+,x_l^+)$ and its largest value at $(x_k^-,x_l^-)$. For angles in
$[0,\pi]$, $\theta+\theta'<\pi$ if $\cos\theta+\cos\theta'>0$, and
$\theta+\theta'>\pi$ if $\cos\theta+\cos\theta'<0$. So the extra condition
in (C3) says that the whole interval of values of $\theta+\theta'$ is on
one side of $\pi$. On $[0,\pi]$ and on $[\pi,2\pi]$ the cosine is monotone,
so its minimum over the interval is attained at an end.

With the claim, \eqref{eq:corners} gives
$1-\cos(\theta-\sigma\theta')<(s+1)^2/(2(i+1)^2)$. Since $t\le i+1$,
\eqref{eq:chord} gives $|ab|<s+1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:local}, given
Proposition~\ref{prop:finite}]
Let $d=d_t(z)$. The function $M_j(u,t,d)$ is a polynomial of degree one in $u^2$ and
$t^2$, without a product term, so its maximum over the rectangle
$[g_j,g_{j+1}]\times[i,i+1]$ is attained at a corner. By (C4),
\[
  M_j(|z|,t,d)+y_{100}\,d(3-d)\le1-\beta_d .
\]
So by \eqref{eq:price} it is enough to show that
\[
  \sum_{a\in P_t(z)}\arm(z,a)-\sum_{\{a,b\}\subset P_t(z)}w(a,b)\le\beta_d .
\]
We bound the arms by Lemma~\ref{lem:armbound} and the bases by
Lemma~\ref{lem:base}, and use (C5). For $d=0$ both sums are empty and
$0\le\beta_0$. For $d=1$ and $d=2$ the first and the second inequality of
(C5) give the bound. For
$d=3$ let the points be in the rings $k,l,m$, and let $\sigma,\tau$ be
the signs of the bases between the first and second, and the first and third
point. There are only two sides, so the second and third point are on the
same side if $\sigma=\tau$ and on opposite sides if $\sigma\ne\tau$. So the
sign of the third base is $\sigma\tau$, as in (C5).
\end{proof}

\section{The sum over all shells}\label{sec:sum}

For the ring $j$ put
\begin{equation}\label{eq:cost}
  K_j=T(n-1)+2\mu-\eta_j\Bigl(1-\frac{g_j^2}{90^2}\Bigr)
  +\nu_j\bigl((1+q)(n-1)-3D\bigr).
\end{equation}

\begin{lemma}\label{lem:sum}
$\displaystyle\sum_{z\in P}K_{j(z)}\le\sum_{z\in P}\sum_{t\in R}
M_{j(z)}\bigl(|z|,t,d_t(z)\bigr)$.
\end{lemma}

\begin{proof}
Fix $z$, and write $j=j(z)$, $d_t=d_t(z)$, $x=|z|^2/90^2$ and
$S'=S/90^2$. Since $\rho=90$, \eqref{eq:rho} and \eqref{eq:deficit} say
\[
  \sum_{t}3\,\frac{t^2}{90^2}=n+S',\qquad
  \sum_{t}(3-d_t)\frac{t^2}{90^2}=n(1-x).
\]
Adding the two gives
$\sum_t(6-d_t)\frac{t^2}{90^2}=n+S'+n(1-x)$. With \eqref{eq:Q}, the four
terms of \eqref{eq:moment} have the sums
\begin{align*}
  &T(n-1),\\
  &\mu\bigl(n+S'+n(1-x)-2(n-1)\bigr)=2\mu+\mu(S'-nx),\\
  &\eta_j\bigl((n-1)(1-x)-n(1-x)\bigr)=-\eta_j(1-x),\\
  &\nu_j\bigl(q(n-1)-Q\bigr)=\nu_j\bigl((1+q)(n-1)-3D\bigr).
\end{align*}
Since $x\ge g_j^2/90^2$ and $\eta_j\ge0$, the third sum is at least
$-\eta_j(1-g_j^2/90^2)$. So
\[
  \sum_{t\in R}M_j(|z|,t,d_t)\ge K_j+\mu\Bigl(S'-\frac{n|z|^2}{90^2}\Bigr).
\]
The last term depends on $z$, but its sum over $z\in P$ is
$\mu(nS'-nS')=0$.
\end{proof}

The sum of the term with $\nu_j$ is an identity, so the sign of $\nu_j$ does not matter here;
$\nu_9$ and $\nu_{10}$ are negative. We only need that $1+3\nu_j>0$.

\begin{table}[t]
\centering
\small
\begin{tabular}{rcrrrr}
\toprule
$j$ & ring & $10^8\eta_j$ & $10^8\nu_j$
 & $10^{10}\bigl(\lambda_j-\frac{41}{108}\bigr)$ & $b_j\le$\\
\midrule
$0$ & $[60,63]$ & $0$ & $17977844$ & $2.41$ & $0.2963$\\
$1$ & $[63,66]$ & $0$ & $19187680$ & $2.35$ & $0.2983$\\
$2$ & $[66,69]$ & $0$ & $21232616$ & $2.26$ & $0.3013$\\
$3$ & $[69,72]$ & $0$ & $22871219$ & $2.20$ & $0.3036$\\
$4$ & $[72,75]$ & $6501757$ & $7190702$ & $3.05$ & $0.2934$\\
$5$ & $[75,78]$ & $7181509$ & $6679562$ & $3.09$ & $0.2911$\\
$6$ & $[78,81]$ & $8415691$ & $6021686$ & $3.14$ & $0.2888$\\
$7$ & $[81,84]$ & $9771204$ & $4449156$ & $3.27$ & $0.2829$\\
$8$ & $[84,87]$ & $11165953$ & $1262730$ & $3.57$ & $0.2700$\\
$9$ & $[87,89]$ & $11570313$ & $-437607$ & $3.75$ & $0.2574$\\
$10$ & $[89,90]$ & $15630693$ & $-1270527$ & $3.85$ & $0.2499$\\
\bottomrule
\end{tabular}
\caption{The constants of the eleven rings. The slope $\lambda_j$ and the
loss $b_j$ are defined in \eqref{eq:lambda}. The fifth column is rounded;
the last column is rounded up.}
\label{tab:cells}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that \eqref{eq:assume} holds. By Lemma~\ref{lem:sum},
Proposition~\ref{prop:local} and Proposition~\ref{prop:total},
\[
  \sum_{z\in P}K_{j(z)}\le\sum_{z\in P}\sum_{t\in R}\bigl(1-\ch(z,t)\bigr)
  \le nD .
\]
So there is a point $z\in P$ with $K_{j(z)}\le D$. Let $j=j(z)$. We solve
$K_j\le D$ for $D$. Since $1+3\nu_j>0$, we get
\begin{equation}\label{eq:lambda}
  D\ge\lambda_jn-b_j,\qquad
  \lambda_j=\frac{T+(1+q)\nu_j}{1+3\nu_j},\qquad
  b_j=\lambda_j-\frac{2\mu-\eta_j(1-g_j^2/90^2)}{1+3\nu_j}.
\end{equation}
Here $1+q=\frac{41}{36}=3\cdot\frac{41}{108}$ and
$T-\frac{41}{108}=\frac1{27\cdot10^8}$, so
\[
  \lambda_j-\frac{41}{108}=\frac1{27\cdot10^8\,(1+3\nu_j)}>0 .
\]
Table~\ref{tab:cells} shows that $b_j<\frac{61}{200}$ for every $j$. Hence
\[
  D>\frac{41}{108}n-\frac{61}{200},
  \qquad\text{that is,}\qquad 41n-108D<32.94 .
\]
The left side is an integer, so $41n-108D\le32$, and
$D\ge\frac{41}{108}n-\frac8{27}>\frac{41}{108}n-\frac3{10}$. This
contradicts \eqref{eq:assume}.

So $D>\frac{41}{108}n-\frac3{10}$ for every set $P$ of $n\ge2$ points in
general position. Then $41n-108D<32.4$, and $41n-108D\le32$ because the left
side is an integer.
\end{proof}

\section{Verification}\label{sec:verify}

\paragraph{How the table was found.} The price table was found by linear
programming, in rounds: solve for a table, look for shells that violate the
local bound, add their inequalities, and repeat. The result was rounded to
integers. This search plays no part in the proof. Only the final integers
matter.

\paragraph{Exact programs.} Two programs, written with the Python standard
library only and using only integer and rational arithmetic, check the local
bound for all $1980$ pairs $(j,i)$. The first one,
\texttt{check\_paper\_conditions.py}, checks Proposition~\ref{prop:finite}
as it is printed here. It takes the numbers $x_k^\pm$, $m_k^\pm$ and
$s_{kl}^\sigma$ from a helper program, \texttt{shell\_witness.py}, in
which $x_k^\pm$ are rational numbers with denominator $10^{15}$, uses the
largest budgets that (C4) allows, rounded down to multiples of $10^{-8}$,
and evaluates every condition (C1)--(C5). In (C5) it goes through the rings
of the points in every order, which gives $7\,932\,968$ inequalities for
three points. It also checks the conditions on
the price table, and that $1+3\nu_j>0$, $\lambda_j>\frac{41}{108}$ and
$b_j<\frac{61}{200}$ for all $j$. The second one,
\texttt{audit\_shell\_bound.py}, takes only the file \texttt{shell-bound-refined.json} as input, does not
use the numbers of the first program, and computes its own bounds for the angles, offsets and base lengths. It treats
the points of a shell as an unordered set, so its counts are smaller. A choice consists of a pair
$(j,i)$ and an unordered selection, with repetition, of a ring and a side of
$zo$ for each point. The program evaluates $3\,458\,886$ choices: $1980$ empty shells, and $36\,052$, $391\,270$ and
$3\,029\,584$ choices with one, two and three points. With the bounds that it computes, the smallest
differences between the two sides of the local bound are about $2.8\cdot10^{-7}$, $5.7\cdot10^{-2}$, $1.6\cdot10^{-7}$ and
$1.4\cdot10^{-7}$ for $0,1,2,3$ points.

\paragraph{Lean.} The whole proof, not only the finite check, is formalized
in Lean~4 with Mathlib. The final statements are
\begin{center}\small
\texttt{Esgk.distinctDistances\_refined\_shell\_integer}\quad and\quad
\texttt{Esgk.distinctDistances\_refined\_shell\_bounds}.
\end{center}
The first one says that $41n\le108D+32$ for every finite set of $n\ge2$ points in general
position. The second one contains $D>\frac{41}{108}n-\frac3{10}$
and the bound $D>\frac38n$ for $n>64$. The Lean counterpart of
Proposition~\ref{prop:finite} is the theorem
\texttt{Esgk.ShellBalance.shellWeights\_valid}; it states the same checks in
a slightly different integer form. Lean's kernel evaluates the
conditions for each of the $1980$ pairs $(j,i)$
(\texttt{decide +kernel}). The numbers $x_k^\pm$ are stored there as
integers $10^{15}(1+x_k^\pm)$. The proof uses no \texttt{sorry} and no
\texttt{native\_decide}, and Lean reports that the final statements depend only on
the three standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. Table~\ref{tab:lean} lists the Lean files for the steps
of the proof.

\begin{table}[t]
\centering
\small
\begin{tabular}{ll}
\toprule
Step & Lean file\\
\midrule
Lemma~\ref{lem:kappa} & \texttt{BisectorWitnessInjective}\\
Lemma~\ref{lem:rho} & \texttt{ThinAnnulus}\\
Lemmas~\ref{lem:endpoint}, \ref{lem:diam}, Proposition~\ref{prop:annulus}
 & \texttt{ShellDiameter}\\
Lemma~\ref{lem:offsets}, equation~\eqref{eq:match}
 & \texttt{ShellMatch}, \texttt{ShellOffsets}\\
Proposition~\ref{prop:total}
 & \texttt{ShellBalance}, \texttt{ShellCharge}, \texttt{ShellGlobal}\\
Lemma~\ref{lem:cos} & \texttt{ShellCosine}, \texttt{ShellCosCheck}\\
Lemma~\ref{lem:armbound} & \texttt{ShellOffsets}, \texttt{ShellOffsetCheck}\\
Lemma~\ref{lem:base}
 & \texttt{ShellPlane}, \texttt{ShellChord}, \texttt{ShellChordCheck}\\
Proposition~\ref{prop:finite}
 & \texttt{ShellCheck}, \texttt{ShellData}, \texttt{ShellCertificate},\\
 & \texttt{ShellCases0}, \dots, \texttt{ShellCases10}\\
Proposition~\ref{prop:local}
 & \texttt{ShellMomentCheck}, \texttt{ShellCost}, \texttt{ShellLocal}\\
Lemma~\ref{lem:sum} & \texttt{ShellMoments}\\
Theorem~\ref{thm:main}
 & \texttt{ShellFinish}, \texttt{ShellBound}, \texttt{ShellConstantGain}\\
\bottomrule
\end{tabular}
\caption{The steps of the proof and the Lean files that contain them.}
\label{tab:lean}
\end{table}

\paragraph{Availability.} The table, the programs and the Lean sources
are archived at Zenodo under the DOI
\href{https://doi.org/10.5281/zenodo.23680960}{10.5281/zenodo.23680960}.
They are also at
\begin{center}\small
\url{https://github.com/mysticflounder/distinct-distances-general-position}.
\end{center}
The SHA-256 checksum of \texttt{shell-bound-refined.json} is
\begin{center}\small
\texttt{37329ae42ae3a5d963dc994c9e54ff49c3c2dce823d85d17befdd120c51c6959}.
\end{center}

\section{Remarks}\label{sec:remarks}

\paragraph{Where $41/108$ comes from.} The constant is tied to the inner
radius of the annulus. If $D\approx cn$, then $Q\approx(3c-1)n$, and the
argument of Proposition~\ref{prop:annulus} gives
$|z|^2\ge(1-4(3c-1))\rho^2$ up to lower-order terms. This lower bound is
$s^2\rho^2$ for $c=(5-s^2)/12$, and $s=\frac23$ gives $c=\frac{41}{108}$.
A smaller $s$ allows a larger $c$, but then the local bound must hold in a
wider annulus. I do not know the best constant that this method can give.

\paragraph{Pinned distances.} Theorem~\ref{thm:main} bounds the total
number of distances. It does not improve the easy bound
$t(p)\ge(n-1)/3$ for the number $t(p)$ of distances from a single point~$p$. Erd\H{o}s and Pach asked whether
$\max_pt(p)\ge(\frac13+\eps)n$ or $\sum_pt(p)\ge(\frac13+\eps)n^2$ for sets
in general position \cite[Problem~2]{EP90}. In December 2026 Lean proofs of positive answers for
all sufficiently large~$n$, with a constant $\eps>0$ that is not computed,
were announced. The proof in \cite{SC} is for the sum, and so also for the
maximum, and it assumes only that no three points are collinear. A separate
proof by Wijaya \cite{Wi} is for the maximum in general position. I have not
checked these proofs. The second question is tied to the number of pairs with two
apexes. Let $N_k$ be the number of pairs $e$ with $\alpha(e)=k$, let
$N=\binom n2$, and let $c_k$ be the number of shells with $k$ points. By
\eqref{eq:count},
\[
  2N_0+N_1=\sum_e\bigl(2-\alpha(e)\bigr)
  =\sum_{z,t}\Bigl(d_t(z)-\binom{d_t(z)}2\Bigr)=c_1+c_2,
\]
and $\sum_p\bigl(3t(p)-(n-1)\bigr)=2c_1+c_2$, because the shells with at
least one point count for $t(p)$. So the numbers $N-N_2=N_0+N_1$ and
$\sum_p(3t(p)-(n-1))$ are within a factor $4$ of each other, and a bound
$N_2\le(1-c)N$ with a constant $c>0$ gives a positive answer to the second
question for large~$n$. Such a bound for large~$n$ is a main step of the proof
announced in \cite{Wi}, and it would also follow from the result announced in
\cite{SC}. Erd\H{o}s and Purdy \cite[p.~313]{EPu76} remark that, for sets in
general position, they cannot even show that the number of isosceles
triangles is $o(n^2)$. The proof above uses the common set $R$ of distances
through \eqref{eq:Q} and does not bound $N_2$.

\appendix
\section{Notation}\label{app:notation}

\begin{center}
\small
\begin{tabular}{lp{11.2cm}}
\toprule
Symbol & Meaning\\
\midrule
$P$, $n$ & the point set and its number of points\\
$R$, $D$ & the set of distances of $P$ and its size\\
$P_t(z)$, $d_t(z)$ & the points of $P$ at distance $t$ from $z$, and their number; at most $3$\\
$Q$ & $3D-n+1$, the number of empty slots around each point\\
$\bis(e)$, $\alpha(e)$ & the perpendicular bisector of the pair $e$, and the number of points of $P$ on it; at most $2$\\
$\cD$, $\kappa$ & the pairs with two apexes, and the map to the pair of apexes\\
$o$, $S$ & the centroid (the origin), and $\sum_{p\in P}|p|^2$\\
$\rho$ & the outer radius of the annulus, $n\rho^2=3\sum_{t\in R}t^2-S$; scaled to $90$ from Section~\ref{sec:annulus} on\\
$\delta$ & the largest distance (Section~\ref{sec:centroid})\\
$g_0,\dots,g_{11}$ & the ring edges $60,63,\dots,87,89,90$\\
$j(z)$, $i(t)$ & the ring of a point and the length interval of a distance; length intervals have width $1$\\
$\ell(e)$, $h(e)$ & the distances from $o$ to the line through $e$ and to $\bis(e)$\\
$W_{jk}$, $A_{jk}$ & the pair weights and transfers of the price table\\
$w(a,b)$, $f(a,b)$ & the weight and transfer of a pair of points\\
$y_m$, $y(x)$ & the offset prices; a step function with steps of width $\frac9{10}$\\
$\arm(z,a)$, $\ch(z,t)$ & the price of an arm and of a shell\\
$T,\mu,q,\eta_j,\nu_j$ & the constants of $M_j$ in \eqref{eq:moment}\\
$K_j$, $\lambda_j$, $b_j$ & the lower bound for the sum of a point in ring $j$, and the slope and loss that it gives\\
\bottomrule
\end{tabular}
\end{center}


\begin{thebibliography}{99}
\bibitem{AB} P.~\'Agoston, K.~Bhowmick, A refinement of Szemer\'edi's
  distinct-distance bound for points in general position, preprint, 2026;
  arXiv:2611.25148.
\bibitem{Av} D.~Avezzano, Distinct distances determined by planar sets in
  general position, preprint, 2026; Hexagon 2612.05244v1,
  \url{https://hexagonmath.org/2612.05244v1}.
\bibitem{AvLean} D.~Avezzano, Superlinear distinct distances and finite
  crescent sizes, Lean development, 2026,
  \url{https://github.com/DavidAvezzano/erdos-98-lean}.
\bibitem{Bh} K.~Bhowmick, A linear improvement of Szemer\'edi's $n/3$ bound
  for distinct distances, preprint, 22 December 2026; arXiv:2612.37958v1. An
  earlier version, HAL hal-05864246, had $\frac1{4400}$ in place of
  $\frac1{200}$.
\bibitem{EPweb} T.~F.~Bloom, Erd\H{o}s Problem \#98,
  \url{https://www.erdosproblems.com/98}, accessed 27 October 2026.
\bibitem{BMP05} P.~Brass, W.~Moser, J.~Pach, \emph{Research Problems in
  Discrete Geometry}, Springer, New York, 2005.
\bibitem{E75} P.~Erd\H{o}s, On some problems of elementary and combinatorial
  geometry, \emph{Ann.\ Mat.\ Pura Appl.} (4) \textbf{103} (1975), 99--108.
\bibitem{EFPR93} P.~Erd\H{o}s, Z.~F\"uredi, J.~Pach, I.~Z.~Ruzsa, The grid
  revisited, \emph{Discrete Math.} \textbf{111} (1993), 189--196;
  doi:10.1016/0012-365X(93)90155-M.
\bibitem{EHP} P.~Erd\H{o}s, D.~Hickerson, J.~Pach, A problem of Leo Moser
  about repeated distances on the sphere, \emph{Amer.\ Math.\ Monthly}
  \textbf{96} (1989), 569--575; doi:10.2307/2325175.
\bibitem{EP90} P.~Erd\H{o}s, J.~Pach, Variations on the theme of repeated
  distances, \emph{Combinatorica} \textbf{10} (1990), 261--269.
\bibitem{EPu76} P.~Erd\H{o}s, G.~Purdy, Some extremal problems in geometry
  IV, \emph{Congr.\ Numer.} \textbf{17} (1976), 307--322 (Proc.\ 7th
  Southeastern Conf.\ Combinatorics, Graph Theory and Computing).
\bibitem{GK} L.~Guth, N.~H.~Katz, On the Erd\H{o}s distinct distances
  problem in the plane, \emph{Ann.\ of Math.} (2) \textbf{181} (2015),
  155--190; arXiv:1011.4105.
\bibitem{Iv} Ivaj1, Erd\H{o}s Problem 98: more than $(13n-12)/36$ distinct
  distances in general position, note and Lean~4 proof, 2026,
  \url{https://github.com/Ivaj1/erdos-98-distinct-distances}, commit
  \texttt{90eb01f}.
\bibitem{ML} M.~Leyva, Distinct distances with no three collinear, notes and
  programs, 2026,
  \url{https://github.com/Mauricio-Leyva/erdos-1082-distinct-distances},
  commit \texttt{c421094}.
\bibitem{v1} A.~McKenna, Distinct distances in general position: an explicit
  improvement of the bound $n/3$, version~1.0.2, 2026;
  doi:10.5281/zenodo.23706854.
\bibitem{Mi} mihai14feb, Erdos1082, Lean~4 development, 2026,
  \url{https://github.com/mihai14feb/Erdos1082}, commit \texttt{54fca0c}.
\bibitem{Nine} backlands420, Nine points in general position determine at
  least 7 distances, note and programs, 2026,
  \url{https://github.com/backlands420/erdos-98-nine-points}, commit
  \texttt{03f83d1}.
\bibitem{Pu} Puniru, Distinct distances without collinear triples, notes,
  programs and a working paper, 2026,
  \url{https://github.com/Puniru01/erdos-1082-note}, commit
  \texttt{1e075b0}.
\bibitem{Sa} sallerk, Erd\H{o}s \#98: the finite end of $D_{gen}(n)$, note and
  programs, 2026, \url{https://github.com/sallerk/erdos-notes}, folder
  \texttt{p98}, commit \texttt{c1a3e91}.
\bibitem{SC} OpenAI Codex and C.~Davis, Solved conjectures: the
  general-position pinned-distance conjecture, Lean~4 proof, 2026,
  \url{https://github.com/1337isnot1337/solved-conjectures}, commit
  \texttt{7ab4f7d}.
\bibitem{ThVerg} ThVerg, Lean~4 proofs of Erd\H{o}s Problems \#98, \#101,
  \#102, \#104 and \#588, and of a variant of \#655, 2026,
  \url{https://github.com/ThVerg/erdos-98-101-102-104-588-655-lean}, commit
  \texttt{00f1879}.
\bibitem{We} D.~Weisenberg, comment in the discussion of Erd\H{o}s
  Problem \#98, 6 September 2026,
  \url{https://www.erdosproblems.com/forum/thread/98}.
\bibitem{Wi} R.~M.~Wijaya, Distinct distances in general position without
  four concyclic points (Erd\H{o}s Problem \#654): a formally verified proof in
  Lean~4, 2026; doi:10.5281/zenodo.25177758.
\end{thebibliography}
\end{document}